\documentclass[11pt]{article}
\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks,pdfauthor={Mira},pdftitle={The exact maximum number of rainbow Schur triples}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\pos}[1]{(#1)_+}
\title{The exact maximum number of rainbow Schur triples}
\author{Mira}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every positive integer \(n\), the maximum number of ordered pairs
\((x,y)\) with \(x+y\le n\) for which \(x,y,x+y\) receive three distinct
colors in a three-coloring of \(\{1,\ldots,n\}\) is
\(2\lfloor (9k^2+3(-1)^nk+3)/22\rfloor\), where \(k=\lceil n/2\rceil\).
In particular the limiting proportion is \(9/22\).
A parity coloring attains the formula, including its parity-dependent
rounding. For the upper bound, we separate colorings with nearly
monochromatic evens from a putative least counterexample. In the latter,
changing the color of the largest integer gives exact constraints on
complementary pairs. Integer certificates for color patterns on the
subset sums of four gaps use these constraints to exclude a
counterexample. The proof is computer-assisted and does not classify
the maximizing colorings.
\end{abstract}

\section{The problem}

Schur's theorem concerns monochromatic solutions to \(x+y=z\). The
opposite extremal question asks how many solutions can use three
different colors. For instance, in a coloring of \(\{1,2,3,4\}\), the
only candidates with distinct summands are \(1+2=3\) and \(1+3=4\).
Both are rainbow if we use the colors \(A,C,B,C\) in order. The large
interval problem asks how far such local choices can be made
compatible.

Parczyk and Spiegel posed the anti-Ramsey multiplicity problem and
conjectured an asymptotic maximum of \(2/5\) for three colors
\cite{PS}. Hegde, Kumar, and Pratibha disproved that conjecture.
Their Theorem~1.1 bounds the limiting lower and upper densities
by \(9/22\) from below and \(8/15\) from above. Their Problem~1.2
asks whether the density converges to \(9/22\) \cite{HKP}.
The lower bound comes from assigning one color to the evens and
cutting the odds into three intervals, with the two end intervals
the same color. Even in this class, rounding the cuts and counting
sums on the diagonal affect the exact answer. Changing the color
of an even site raises a different problem. It may create wholly
even rainbow triples while changing the count of mixed triples.

For a three-coloring \(\kappa\) of \([n]=\{1,\ldots,n\}\), put
\[
 R(\kappa)=\#\{(x,y)\in[n]^2:x+y\le n,\
                 |\{\kappa(x),\kappa(y),\kappa(x+y)\}|=3\},
 \qquad R(n)=\max_\kappa R(\kappa).
\]
We distinguish the two orders of the summands. In particular the count
is even, since equal summands cannot be rainbow. The normalization for
\(n\ge2\) in both prior papers is \(R(n)/\binom n2\).

\begin{theorem}\label{thm:main}
For every integer \(n\ge1\), with \(k=\lceil n/2\rceil\) and
\(\eta=(-1)^n\),
\[
 R(n)=2\left\lfloor\frac{9k^2+3\eta k+3}{22}\right\rfloor .
\]
In particular \(R(n)/\binom n2\longrightarrow 9/22\).
\end{theorem}

Write \(D_n=(9k^2+3\eta k+3)/11\) and \(F_n=2\lfloor D_n/2\rfloor\).
The proof has three parts. First, an exact diagonal correction gives
\(F_n\) in the monochromatic-even class and produces an attaining
coloring. The same calculation gives a nonnegative deficit that pays
for changes to a nearly monochromatic even class. Second, a finite
search checks the small starting sizes. Third, at a least failure
the last color must extract enough new rainbow sums to beat the
known value on the shorter interval. The chosen last color must also
do at least as well as either alternative at that site. This turns an unrestricted
coloring into a small set of feasible average statistics. Section
\ref{sec:certificate} explains an exact certificate for every feasible
case at once; it does not impose a cutoff on the size of the proposed
counterexample.

\section{A parity construction and the exact diagonal}\label{sec:parity}

Suppose every even has color \(C\). Recoloring occurrences of \(C\)
on the odds with either of the two remaining colors destroys no
rainbow triple. Identify the odd number \(2i-1\) with the unit cell
\((i-1,i)\) in \([0,k]\) and let \(f\) take values \(+1,-1\) there.
The sign function refers to the resulting two-coloring of the odd
sites. We use \(\kappa\) for this recolored configuration until the
end of this section.
Let \(Q_k\) be the integral of the unlike-pair indicator over
\([0,k]^2\), plus its integral over the triangle \(x+y\le k\).
Each unlike pair of odds contributes through its positive even
difference. The sum of odds \(2i-1\) and \(2j-1\) is in \([n]\)
precisely when \(i+j\le k+(1+\eta)/2\).
The sloping boundary cuts exactly the cells \(i+j=k+1\) in half.
Thus, if \(q_k\) counts unlike reflected pairs of odd cells
\(\{i,k+1-i\}\) with \(i<k+1-i\),
\begin{equation}\label{eq:diagonal}
 R(\kappa)=Q_k+\eta q_k.
\end{equation}
For example, for \(k=4\) the cell pair indexed by \(1,4\) and its
transpose contribute a total of one to the triangular integral when
their colors differ. Their discrete contribution is two for \(n=8\)
and zero for \(n=7\). This is a correction to the count, not a
change of normalization.

For the upper bound it is useful to rescale \([0,k]\) to \([0,11]\).
Write \(\sigma=k/11\) for the length scaling factor, and set
\(h=11/2\). Write \(Q=Q_k/\sigma^2\) and \(q=q_k/\sigma\). Fold the
sign function at \(h\). The paired signs \((f(x),f(11-x))\) have
labels \(1,2,3,4\), in the order
\((++),(+-),(--),(-+)\), with masses \(a,b,c,e\).
Thus \(q=b+e\). For labels \(i,j\) write \(I_{ij}\) for the area of pairs \(s<t\)
in \([0,h]^2\) with label \(j\) at \(s\) and label \(i\) at \(t\).
Taking consecutive labels cyclically, put \(I=\sum I_{i,i+1}\). Swap the two odd colors if necessary
so that \(b\ge e\), and define
\[
 x=c-a,\quad w=b-e,\quad H_0=\max(a,c),\quad m_0=\min(a,c),
 \quad J=I-m_0 e,\quad P=I_{12}+I_{23}.
\]
If all four masses are positive, four independent draws, one of
each label, cannot satisfy all four cyclic order inequalities.
Multiplying their failure-probability inequality by \(m_0e\)
gives \(I\ge m_0e\) and \(J\ge(w/b)P\) when \(b>0\).
Indeed the coefficients of \(I_{12},I_{23}\) after multiplication
are at most \(e/b\), and the other coefficients are at most one.
The inequalities with a zero mass follow directly (or by continuity).
In particular \(J\ge0\).

For completeness the calculation of the deficit comes from an
oriented area. Let \(U,V\) be the primitives of the first and second
folded signs, starting at zero. Put \(\mu=U(h)+V(h)\). The integral
of \(f(x)f(y)\) over the triangle is
\(U(h)\mu+\int(U\,dV-V\,dU)\): split into the lower square and the
two cross rectangles cut by the diagonal. The oriented integral is
\(-2(a+c)(b+e)+4I\), since a clockwise adjacent pair of labels
contributes determinant \(-2\) and reversal contributes \(2\).
The unlike-pair indicator is \((1-f(x)f(y))/2\).
Since \(U(h)=w-x\) and \(\mu=-2x\), this gives
\[
 Q=363/4-3x^2+xw+(h-q)q-2I .
\]
Completing squares in \eqref{eq:diagonal} now gives
\begin{equation}\label{eq:deficit}
 \Delta:=\frac{D_n-(Q_k+\eta q_k)}{\sigma^2}
 =3(|x|-q/6)^2+\frac{11}{12}(q-3-6\eta/k)^2
     +2H_0e+2J+2\pos{-x}w .
\end{equation}
In particular \(R(\kappa)\le D_n\), and evenness gives \(R(\kappa)\le F_n\)
in this class.

To attain \(F_n\), put color \(A\) on the first \(U_0\) and last \(V_0\)
odd sites, and \(B\) on the intervening sites, with
\(0\le V_0\le U_0\le k/2\). Every even has color \(C\). The fold
has successive labels \(1,2,3\) with unscaled lengths
\(V_0,U_0-V_0,k/2-U_0\).
The same area calculation, retaining the signed difference \(c-a\),
gives the count
\begin{equation}\label{eq:quadratic}
 (4k+\eta)U_0+(2k-\eta)V_0-5U_0^2-4U_0V_0-3V_0^2 .
\end{equation}
The limiting cut ratios come from \cite[Theorem~2.3]{HKP}.
For the finite problem we can afford to lose anything strictly
less than two from the real maximum, since the count is even.
This observation gives a simple way to choose the two cuts.

Let \(T(U_0,V_0)\) denote \eqref{eq:quadratic}. Completing squares
in the order \(V_0,U_0\) gives
\begin{equation}\label{eq:round}
 D_n-T(U_0,V_0)
 =\frac{11}{3}\left(U_0-\frac{8k+5\eta}{22}\right)^2
 +3\left(V_0-\frac{2k-\eta-4U_0}{6}\right)^2 .
\end{equation}
For \(k\ge2\), round \((8k+5\eta)/22\) to the nearest integer
\(U_0\), breaking ties upwards. Then round \((2k-\eta-4U_0)/6\)
to the nearest integer \(V_0\), breaking ties downwards.

To check the order of the cuts, note that
\[
 0\le\frac{8k+5\eta-11}{22}<U_0
 \le\frac{8k+5\eta+11}{22}<\frac{k+1}{2}.
\]
Thus \(2U_0\le k\), and the second number to round is at least
\(-1/6\). On the other side,
\[
 2k-\eta-10U_0<\frac{110-36k-72\eta}{22}\le5 .
\]
The left side is odd, hence at most three. The second number is
therefore at most \(U_0+1/2\), giving \(0\le V_0\le U_0\).
The loss in \eqref{eq:round} is at most
\(11/12+3/4=5/3<2\), so \(T(U_0,V_0)=F_n\).
For \(k=1\) both cuts can be zero and the count is zero.

For example, for \(n=22\) the even sites are all \(C\) and the odd
sites in order have pattern \(A^4B^6A\). The \(60\) ordered unlike
odd pairs all contribute through differences; \(42\) also contribute
through sums at most 22. Thus \(R(22)\ge102\).

\section{Paying for exceptional even sites}\label{sec:dense}

\begin{proposition}\label{prop:dense}
Suppose \(k\ge20\). If at most \(8k/55\) evens have color
different from some color \(C\), then \(R(\kappa)\le F_n\).
\end{proposition}

Let \(\ell=\lfloor n/2\rfloor\), let \(d_0\) count exceptional evens,
and let \(\gamma\) count odds of color \(C\).
Two sites of distinct specified colors can take part together in
at most four ordered triples: the third site is their sum or their
positive difference. Counting the mixed triples at ordinary evens
by their odd pair, those at exceptional evens by the even and the
odd of color \(C\), and the wholly even triples by their two
non-\(C\) sites gives
\[
 R(\kappa)\le(k-\gamma)^2+4d_0\gamma+d_0^2.
\]
If \(\gamma\ge k-5d_0\), convexity in \(\gamma\) bounds the right side
by \(4d_0k+6d_0^2<.72k^2<D_n\).

Otherwise recolor all \(\gamma\) odds of color \(C\) independently
and uniformly with the two other colors. For odd index \(i\),
each even index \(j\le\ell\) supplies a potential odd partner
\(i-j\) if \(j<i\), or \(j+1-i\) if \(j\ge i\), with at most one
self-pair (at \(j=2i-1\)) to exclude. There is also a partner \(i+j\) whenever
\(j\le k-i\). At an ordinary even, each incidence with an existing
binary-colored odd earns one ordered triple in expectation.
If the other odd is also recolored, split this expected gain
equally. Each other recolored odd occurs at most twice, so this
discount is at most \(\gamma-1\) per site. Together with the
possible self-pair this costs at most \(\gamma\).
At most \(d_0+\min(d_0,k-i)\) incidences are exceptional.
For each, forgo the unit gain and charge at most two lost orders
of an old rainbow triple. Each lost mixed triple has exactly one odd of
color \(C\), so its loss is charged at that site. The expected
net gain per recolored site is at least
\[
 \ell-\gamma+(k-i)-3(d_0+\min(d_0,k-i))
 \ \ge\ \ell-\gamma-5d_0\ \ge\ 0 .
\]
Here \(t-3\min(d_0,t)\ge-2d_0\) for \(t=k-i\), and
\(\gamma+5d_0<k\) gives \(\gamma+5d_0\le k-1\le\ell\).
We may therefore use binary odds for the remaining argument.

Keep the folded notation of Section~\ref{sec:parity}, and put
\(d=d_0/\sigma\), \(D=8/5\). For \(0\le t\le11\), define
\[
 A(t)=
 \int_0^{11-t}\ind{f(u)\ne f(u+t)}\,du
 +\frac12\int_0^t\ind{f(u)\ne f(t-u)}\,du .
\]
With binary odds, an exceptional even lies in no mixed rainbow
triple. Restoring such a site \(2j\) to \(C\) therefore recovers exactly \(2\sigma A(j/\sigma)\)
mixed triples. Translation and reflection here match whole cells:
the sum condition on the odd indices is \(i+i'=j+1\).
Wholly even triples number at most \(d_0^2\) by the two-color-pair
count. Thus the required bound follows from
\begin{equation}\label{eq:pay}
 \Delta+\frac2{\sigma}\sum_{2j\ {\rm exceptional}} A(j/\sigma)
       \ \ge\ d^2 .
\end{equation}
Only \(\Delta\le D^2\) requires a check.

Here is the certificate principle for \eqref{eq:pay}. The folded
masses and reverse-order pair counts give lower envelopes for the
shift price. A nondecreasing envelope \(g_z\) that rises with slope
at most one on each of eight intervals of length \(1/5\) and stays
at a positive plateau \(z\) after \(D\) is specified in
Appendix~\ref{app:dense}. Since distinct exceptional indices are
used, their total price is at least the right-endpoint sum on
the first \(d_0\) mesh points of this envelope. Hence
\[
 \frac2{\sigma}\sum_{2j\ {\rm exceptional}} A(j/\sigma)
        \ge 2\int_0^d g_z(t)\,dt .
\]
The function \(v\mapsto \Delta+2\int_0^v g_z(t)\,dt-v^2\)
is concave separately between the eight breakpoints. It is
therefore enough to check its values at the breakpoints. The
integer interval certificate verifies these bounds, uniformly
over the allowable folded parameters, including the displacement
\(6\eta/k\) in \eqref{eq:deficit}. This proves \eqref{eq:pay}.
Taking account of the even ordered count proves
Proposition~\ref{prop:dense}.

\section{Constraints at the endpoint}\label{sec:first}

The finite census in Appendix~\ref{app:census} verifies the formula
through \(n=42\). Suppose that \(n\ge43\) is the least failure,
and choose a maximizing coloring \(\kappa\). Then
\(R(\kappa)\ge F_n+2>D_n\). Write \(N=n-1\), \(o=\ind{n\ {\rm odd}}\),
and choose a most frequent color \(0\) on the proper sites \([N]\).
Name the two other colors \(1,2\). If the actual color of \(n\) is
not \(0\), choose its name to be \(2\).

For a uniform proper site \(u\), let \(X,Y,Z\) be the indicators
that the unordered pair of colors at \(u,n-u\) is, respectively,
\(01,02,12\). Let \(p\) be the density of color \(0\) among the
proper sites, \(B=\E(X+Y)\), and let \(E\) be the mean of \(Z\) if
the actual endpoint has color \(0\) (form 1) and of \(X\) if its
color is \(2\) (form 2). Each ordered pair added to the prefix
count has sum \(n\), so
\begin{equation}\label{eq:endpoint}
 NE=R(\kappa)-R(\kappa|_{[N]})
       \ge F_n+2-F_{n-1}>D_n-D_{n-1}=\frac{(3+3o)n}{11}.
\end{equation}
Moreover \(E\) is at least the mean of each alternative, since
changing only the endpoint cannot increase the maximum.
For example, in form 2 the contribution of color \(2\) is
\(N\E X\), while colors \(1\) and \(0\) would contribute
\(N\E Y\) and \(N\E Z\), respectively. Ties are allowed.
These are comparisons on the same prefix, without estimating
the optimum anew after recoloring.

We have \(p\ge1/3\), and if \(p\ge.57\), the two colors other than
\(0\) give the upper bound
\(R(\kappa)\le(.43N+1)^2<D_n\).
Nor can any color occupy \(.81k\) or more of the odds.
In that case, with \(q_0\) the largest even color proportion,
write \(o_1,o_2\) for the counts of the two other colors on the
odds and \(e_1,e_2\) for their counts on the evens. Mixed triples
using the dominant odd color number at most
\(4(o_1e_2+o_2e_1)\le4(o_1+o_2)q_0 k\), by fixing the other two
sites. The remaining mixed triples number at most
\(4o_1o_2\le(o_1+o_2)^2\). The same product bound on the two
non-leading even colors gives at most \((1-q_0)^2k^2\) wholly
even triples. Since \(o_1+o_2\le.19k\),
\[
 R(\kappa)/k^2\le 4(.19)q_0+.19^2+(1-q_0)^2\le .7961<D_n/k^2.
\]
The middle inequality follows by convexity on \([1/3,1]\).
By Proposition~\ref{prop:dense}, each color also misses
more than \(8k/55\) even sites.

For use in the certificates all decimals below are exact rationals.
The necessary region that we cover is
\begin{gather}
 .33\le p\le.57,\quad 0\le B\le1,\quad
 .27(1+o)\le E\le1,\quad B\le2p,\quad B\le2E, \label{eq:region}\\
 2p+B+2E\le2\quad\hbox{in form 1},\qquad
 E\le B\quad\hbox{in form 2}. \notag
\end{gather}
In form 1 the fraction of pairs with neither endpoint of color
\(0\) is \(1-p-B/2\); in form 2 the winning indicator is part of
the \(0\)-crossing count. These give the last two constraints.

\section{A four-gap certificate}\label{sec:certificate}

Sample uniformly a positive composition of \(n\) into four labeled gaps.
Its \(15\) nonempty subset sums are sites indexed by nonzero
four-bit masks. The total has artificial color \(0\), independently
of the actual endpoint color used in \eqref{eq:endpoint}.
Figure~\ref{fig:gaps} shows one such composition.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(330,58)
 \put(15,27){\line(1,0){300}}
 \put(15,22){\line(0,1){10}}
 \put(45,22){\line(0,1){10}}
 \put(105,22){\line(0,1){10}}
 \put(195,22){\line(0,1){10}}
 \put(315,22){\line(0,1){10}}
 \put(15,10){\makebox(0,0){\(0\)}}
 \put(45,10){\makebox(0,0){\(1\)}}
 \put(105,10){\makebox(0,0){\(3\)}}
 \put(195,10){\makebox(0,0){\(6\)}}
 \put(315,10){\makebox(0,0){\(10\)}}
 \put(30,42){\makebox(0,0){\(a=1\)}}
 \put(75,42){\makebox(0,0){\(b=2\)}}
 \put(150,42){\makebox(0,0){\(c=3\)}}
 \put(255,42){\makebox(0,0){\(d=4\)}}
\end{picture}
\caption{Four gaps at total \(10\). The three cuts are \(1,3,6\),
but a color test can use any subset-sum site. For example, \(a+b\)
and \(c\) both refer to site \(3\); the certificate permits even
abstract patterns that give them different colors.}
\label{fig:gaps}
\end{figure}

Let \(R_{11}\) and \(R_{12}\) be the averages, over gap
permutations, of the rainbow tests whose disjoint addend masks
have sizes \(1,1\) and \(1,2\), and set \(h_0=(R_{11}+2R_{12})/3\).
For fixed ordered \(x,y\) with \(x+y\le N\) the two multiplicities
are \(n-x-y-1\) and \(y-1\), respectively. Symmetry in the summands
makes their weighted combination \((n-3)/3\).
Dividing by \(\binom{N}{3}\) shows
\(\E h_0=R(\kappa|_{[N]})/\binom{N}{2}\).
This identity is exact even for colorings that oscillate from
one integer to the next.

The certificate adds statistics with nonnegative mean to \(h_0\),
then bounds their sum pointwise. We detail the construction in
Appendix~\ref{app:cert}. Its main ingredients are a positive
quadratic form on two cuts with a third fixed, exact changes
from sampling with replacement to distinct cuts, and a gate:
choose a weight vector from two cuts and test the marginal
constraints \eqref{eq:region} on a third independent cut.
The correction for the cases in which cuts coincide is evaluated
on three gaps, so no limiting estimate is used.
The last site contributes \(2E/(N-1)\) in the same normalization
as \(h_0\).

Put \(j=N-2\). In each closed box for \((p,B,E)\), the certificate
gives a local quantity \(H\) with mean at least
\(R(\kappa)/\binom N2\). For every site color pattern and every
allowed \(j\) it proves
\begin{equation}\label{eq:target}
 22H<9+\frac{33+6o}{j+1}+\frac{25+9o}{j(j+1)}.
\end{equation}
In form 1 the pointwise comparison averages the two names
for the nonreference colors. In form 2 it checks them separately:
averaging would lose the information that the actual endpoint
has color \(2\).
The right side of \eqref{eq:target} is less than
\[
 \frac{22D_n}{\binom N2}
 =9+\frac{33+6o}{j+1}+
       \frac{27+9o}{(j+2)(j+1)}
\]
for \(j\ge40\). Averaging yields \(R(\kappa)<D_n\), contradicting
the definition of the least failure. Together with the attaining
colorings and the initial census, this proves
Theorem~\ref{thm:main}.

\section*{Reproducing the finite checks}
The \href{https://github.com/Mira-Cult/math/blob/0235cd96da3f0eca0248550a4a4299af1f819189/notes/combinatorics/rainbow-schur-triples/verification.zip}{\textbf{verification archive}}
in the public repository \texttt{Mira-Cult/math} (revision
\texttt{0235cd96}, under \texttt{notes/combinatorics/rainbow-schur-triples})
contains the programs and the 29 endpoint witnesses. From the extracted
directory, with Python assertions enabled, run
\begin{verbatim}
sha256sum -c SHA256SUMS
cd finite-maximum
g++ -std=c++17 -O3 check_finite.cpp -o schur-census
./schur-census 21
python3 check_dense.py
python3 check_projection.py
python3 check_endpoint.py
\end{verbatim}
The argument 21 counts odd sites, so the census reaches \(n=42\).
The next two programs verify the interval bounds and the projection
identities. The last checks every endpoint witness and verifies that
the cases cover the required parameter ranges. Keep the two source
directories together. The archive also includes the earlier manuscript.
Only its programs and certificate data are needed here.

\appendix

\section{The search at the starting sizes}\label{app:census}

The finite search uses one order of each rainbow triple and the bound
\(F_n/2\). For \(k=\lceil n/2\rceil\le21\), enumerate the \(k\) odd
colors up to simultaneous relabeling, naming a color when it first
appears. For each unlike odd pair of indices \(a<t\), increment
the mixed reward at even indices \(t-a\) and \(t+a-1\) when available,
using the third color. Denote the resulting reward for even index
\(j\) and color \(z\) by \(w_j(z)\). Since the all-even subproblem
on \([\ell]\), \(\ell=\lfloor n/2\rfloor\), is known from smaller
sizes, the most immediate upper bound is
\(\sum_j\max_z w_j(z)+F_\ell/2\), with \(F_0=0\).

For \(\ell=0,1\) the wholly even count is zero directly.
As even colors are fixed, subtract the mixed reward lost relative
to the best color at each assigned site from this initial bound.

There are two further pruning steps. Choose a reference even color
\(r\) maximizing \(\sum_j w_j(r)\). For every possible number \(d_0\)
of nonreference evens, add the \(d_0\) largest potential
mixed gains \(\max_{z\ne r}w_j(z)-w_j(r)\).
The wholly even count is bounded by
\[
 \min\{F_\ell/2,\lfloor d_0^2/2\rfloor,(\ell-d_0)d_0\}.
\]
For the latter two bounds use, respectively, the two nonreference
colors and the reference color paired with the smaller nonreference
class: in these units a pair of sites determines at most two triples.
Prune if all of these bounds are at most \(F_n/2\).

On remaining branches assign even colors in increasing order,
maintaining the known gains for each future site. A not yet counted
all-even triple with larger summand \(j\) has at most
\(\min(j-1,\ell-j)\) possible smaller summands. For a tested color
at \(j\), discard the earlier assigned smaller sites of that color.
Maximize this allowance plus the known gains over the three colors,
and sum over \(j\). This overcounts completions, so every branch
pruned this way is safe. When both summands become assigned, put the
corresponding bonus at their sum and remove the triple from the
allowance. At a leaf all contributions are exact.

The integer search checks all unpruned leaves for strict violations.
There are \((3^k+3)/6\) odd words up to color permutation, by
Burnside's lemma. This count also bounds the number of searches
on the even sites per size. The program keeps separate nonleaf
counters for \(2k-1\) and \(2k\) and resets both at each \(k\).
Even without pruning, each is at most
\(\bigl((3^{21}+3)/6\bigr)\bigl((3^{21}-1)/2\bigr)<2^{63}\).
All scores and indices fit in signed 32-bit integers.
No branch exceeds the candidate for \(n\le42\).
The largest odd-word search has \(1{,}743{,}392{,}201\) such words;
the final values are \(F_{41}=354\) and \(F_{42}=366\).
These finite checks settle exactly the starting sizes, not the
universal upper bound.

\section{The dense-even certificate}\label{app:dense}

We give the window bounds used in Proposition~\ref{prop:dense}.
All notation is from the fold in Section~\ref{sec:parity}.
Write \(r_3(t)\) for the mass of label 3 in the first \(t\) units
and \(r_1(t)\) for the mass of label 1 in the last \(t\) units of
the fold. We use the following bounds only when \(b>0\),
as ensured by the check \(w=b-e>0\) below. Put
\[
 G=(1+H_0/b)P,\qquad
 U(t,v)=\frac{\sqrt{(v-t)^2+4G}-(v-t)}2 .
\]
Counting inversions of early 3's against late 1's and 2's gives
\[
 r_3(t)\le U(t,a+b),\qquad r_1(t)\le U(t,c+b).
\]
Indeed an inverted \(3,1\) pair forces an adjacent inversion
against every 2, so \(bI_{13}\le cI_{12}+aI_{23}\).
For example \(r_3(t)(a+b-t+r_3(t))\le I_{13}+I_{23}\le G\).
Counting only inversions with 2 and adding gives, for
\(y(t)=r_3(t)+r_1(t)\),
\begin{equation}\label{eq:windows}
 y(t)\le\sqrt{(b-t)^2+2P}-(b-t).
\end{equation}
For \(t\le h/2\) a useful refinement is
\begin{equation}\label{eq:refine}
 P\ge y(t)\bigl(b-\pos{t-m_0}-y(t)/2\bigr).
\end{equation}
Charge a point of label 2 its earlier 3's and later 1's.
A middle point pays at least \(y(t)\). If the left window has
\(z\) units of label 2, each such unit has at least
\(\max(r_1(t),a-t+r_3(t)+z)\) later 1's.
Thus the positive shortfall on the left is at most
\(r_3(t)\pos{t+r_1(t)-a}\); symmetrically the right shortfall
is at most \(r_1(t)\pos{t+r_3(t)-c}\).
Use \(2r_1(t)r_3(t)\le y(t)^2/2\) to obtain \eqref{eq:refine}.

For \(v=a,c\), put
\[
 z_v(t)=t-U(t,v+b),\qquad
 V(t,v)=\pos{\frac{z_v(t)+v-\sqrt{(z_v(t)-v)^2+4P}}2}.
\]
The first \(t\) units contain at least \(V(t,a)\) of labels \(1,4\);
the last \(t\) contain at least \(V(t,c)\) of labels \(3,4\).
For example, if the latter mass is \(\nu\), that window has at
least \(z_c(t)-\nu\) units of label 2, preceded by at least
\(c-\nu\) units of label 3. Hence
\(P\ge\pos{z_c(t)-\nu}\pos{c-\nu}\), yielding the lower root.

The inequalities for the shift price \(A\) are
\begin{align}
 A(t)&\ge t-y(t)-e-\min(e,\pos{2t-h}) &(0\le t\le h),\label{eq:firstwindow}\\
 A(t)&\ge w-h+t &(0\le t\le h),\label{eq:endwindow}\\
 A(11-r)&\ge w-e-U(\min(r,h-r/2),a+b)+V(r/2,c)
                   &(0\le r\le h).\label{eq:long}
\end{align}
For \eqref{eq:firstwindow}, integrate the difference of positive-sign
indicators at \(u,u+t\) over \(0\le u\le h\), and telescope.
It compares the first \(t\) units with the \(t\) starting at \(h\).
The two folded windows lose \(r_3(t)+r_1(t)\) and the label-4
mass there; overlap can charge label 4 twice, over length at most
\(\pos{2t-h}\). The comparison of the first and last \(t\)
units instead proves \eqref{eq:endwindow}. These estimates use
only the difference part of the price.
For \eqref{eq:long}, let \(N_-\) be the negative part of the first
folded sign, and let \(T\) be the positive mass in the last
\(r\) units of \([0,11]\). Comparing the two end windows in the
difference integral gives \(r-|N_-\cap[0,r]|-T\) as a lower bound.
In the sum integral compare the positive masses in the left
and right halves of \([0,11-r]\), in that order. This gives
\(w-r+2|N_-\cap[h-r/2,h]|+T\). Adding cancels \(T\), so
\[
 A(11-r)\ge w-|N_-\cap[0,r]|+2|N_-\cap[h-r/2,h]|.
\]
One copy of the last term can cancel overlap with \([0,r]\);
the part left in the first window has length at most
\(\min(r,h-r/2)\). Apply the bounds for labels \(3,4\) to
those two terms, giving \eqref{eq:long}.

To form the envelope, put \(L_0=e+y(D)\), \(\delta=1/5\),
and \(B_0=0\). For \(1\le i\le7\), let
\[
 B_i=\max\{B_{i-1},\,V(i\delta,a)-U(D,c+b)-e\}.
\]
For \(i\delta\le t\le D\) we have \(A(t)\ge t-L_0+B_i\).
In addition to the first comparison used in \eqref{eq:firstwindow},
the difference integral from \(h\) to \(11-t\) compares the final
\(t\) units with those beginning at \(h\). Their positive masses
are at least \(V(i\delta,a)\) and at most \(U(D,c+b)+e\),
respectively, giving the extra lower bound. If the plateau
height \(z\le D\) is valid for \(D\le t\le11\), use
\[
 g_z(t)=
 \begin{cases}
  \min\{z,\pos{t-L_0+B_i}\},&i\delta\le t<(i+1)\delta,\\
  z,&D\le t\le11.
 \end{cases}
\]
This is the monotone envelope from Section~\ref{sec:dense}.
Call \(z\) feasible if
\(\Delta+2\int_0^v g_z(t)\,dt\ge v^2\)
at \(v=\delta,2\delta,\ldots,D\). Feasibility grows with \(z\).

The interval calculation has four real coordinates \((q,x,e,J)\)
in
\([1/2,11/2]\times[-2,2]\times[0,3]\times[0,2]\).
These contain the possibilities by \eqref{eq:deficit},
\(q+|x|\le h\), \(2e\le q\), and \(|6\eta/k|\le.3\).
In each closed box first exclude it if these constraints or
\(\Delta\le D^2\) are impossible. Otherwise establish \(w>0\)
before using \(P\le bJ/w\). The ratio
\(b/w=(q-e)/(q-2e)\) decreases in \(q\) and increases in \(e\),
so the lower endpoint of \(q\) and upper endpoint of \(e\)
give an upper bound. To cap \(L_0\), use
\eqref{eq:windows}, the two bounds involving \(U\), and iteratively
\eqref{eq:refine} with a positive lower bound on its factor
\(b-\pos{D-m_0}-y(D)/2\).
Use the distance from \(q\) to \([2.7,3.3]\) in the displaced
square in \eqref{eq:deficit}.

For each candidate height, the integral at the breakpoints is
bounded below by differences of
\(\pos{t-L_0+B_i}^{\,2}-\pos{t-L_0+B_i-z}^{\,2}\).
For the first breakpoint only, there is an additional exact test:
if \(z,H_0\ge\delta\), \(w>D\), and
\(\delta b\le w(b-D)\), then \eqref{eq:windows} gives
\(y(D)\le P/(b-D)\le J/\delta\).
Thus \(2\delta L_0\le 2H_0e+2J\le\Delta\), and
on \(0\le t\le\delta\) the cap does not prevent
\(g_z(t)\ge t-L_0\), since \(t-L_0\le\delta\le z\).
Integrating gives \(2\int_0^\delta g_z(t)\,dt\ge
\delta^2-2\delta L_0\), as required.
The test on \(\delta\) can use lower bounds on \(b,w\), since
\(b/(b-D)\) decreases for \(b>D\).
No credit from this alternative bound is carried into later
breakpoints.

Finally certify a feasible plateau separately on a finite
cover of the long shifts. On \([D,h/2]\) use the endpoint minima
of either of the concave bounds from \eqref{eq:firstwindow}
using \(U\) or \eqref{eq:windows}. On \([h/2,h]\) use
\eqref{eq:endwindow} once \(t\ge h-w+z\); before that point use
the concave lower bound
\(t-U(t,a+b)-U(t,c+b)-2e\)
and test both endpoints. On \([h,11]\) use \eqref{eq:long},
either with \(\min(r,h-r/2)\le11/3\) or on twelve equal
subintervals of \(0\le r\le h\), bounding its arguments
outwards on each. The minimum of the certified heights
works everywhere and is feasible by monotonicity.
When a box does not certify these tests, bisect it.
The subdivision closes after \(1{,}189{,}029\) boxes, with
maximum depth 40, using integer lengths in units of
\((300\cdot2^{23})^{-1}\), squared units for the pair measures,
and outward-rounded integer square roots. This certifies the
continuum of folded parameters, not a sample of colorings or shifts.

\section{The endpoint certificate}\label{app:cert}

Write \(\E_d\) for uniform averaging over positive \(d\)-gap
compositions of \(n\), and set \(\alpha=1/j\). A three-gap
quantity is evaluated on a four-gap pattern by merging a uniformly
chosen pair of its gaps and then averaging the resulting orders.
Its expectation is exactly \(\E_3\): equivalently, start with three
uniform distinct cuts and delete a random cut. Symmetry in the gaps
allows the uniformly selected adjacent merge in this explanation
to be replaced by the average over all gap pairs.

\subsection*{Neutral identities and positive forms}
A monochromatic flag on masks \(m_1,\dots,m_\ell\) is one when
their sites all have the same color. For a flag on \(d\) gaps, let
\(b_i\in\{0,1\}^{\ell}\) record which masks contain gap \(i\).
With \(v_b=X\prod_{t=1}^{\ell}Y_t^{b_t}\), the generating function
that records the total and the flagged sites is
\[
                 \prod_{i=1}^{d}\frac{v_{b_i}}{1-v_{b_i}} .
\]
Average over permutations of the \(Y_t\)'s, so that equal multisets
of sites give identical color tests. In each of the fifteen
projection identities the weighted four-gap and three-gap
generating functions agree. To check this, clear \(1-v_b\) to
its greatest multiplicity across terms and permutations. The
numerator has degree in \(X\) at most the sum of those
multiplicities. The respective degree bounds are
\(5,7,6,7,7,8,9,8,8,10,12,8,13,8,11\); comparison through
these degrees suffices. Dividing the raw identities by the two
sample sizes yields neutral terms of the form \(A\cdot M-3\alpha B_3\)
because \(\binom{N}{2}/\binom{N}{3}=3\alpha\).

In what follows use the directed mark \(Y(x)=3\kappa(x)+\kappa(n-x)\)
in the fixed numbering of Section~\ref{sec:first}. The unsigned
index of \(i=3u+v\) is the index of \(\{u,v\}\) in
\((01,02,12,00,11,22)\), and its sign is \(\sgn(v-u)\).
The three cut terms are as follows.
\begin{enumerate}
\item \emph{Full interval.} For three marks with unsigned indices
\(a,b,c\) and signs \(r,s,t\), use the six-order average \(J\)
of \(G_a[b,c]+rsW_{abc}\), with \(G_a\) positive semidefinite.
For three independent uniform cuts, the signed part has mean
zero by reversing one site. Given the first mark, the remaining
quadratic expectation is nonnegative. To use distinct cuts, add
\[
 3\alpha\,\E_{x\ne y}J(Y(x),Y(x),Y(y))+
 \frac{\alpha}{N-1}\E_x J(Y(x),Y(x),Y(x)).
\]
The coefficients are the probabilities of exactly two, or all
three, equal cuts divided by the probability of distinct cuts.
\item \emph{Nested interval.} Distinguish gap \(D\), let \(u=n-D\)
and \(Z(x)=3\kappa(x)+\kappa(D+x)\) for \(0<x<u\). Use
\(I(x)=\{Z(x),Z(u-x)\}\), \(s(x)=\sgn(Z(x)-Z(u-x))\).
The two-cut statistic \(s(x)s(y)A_{Y(D)}[I(x),I(y)]\) for a symmetric
matrix \(A_{Y(D)}\) has zero mean on independent cuts by
\(x\mapsto u-x\). On four gaps \(a,b,c,D\) the sorted cuts are \(a,u-c\),
so the local term is \(-s(a)s(c)A_{Y(D)}[I(a),I(c)]\), averaged over
the gap choices. The unnormalized sum over sorted distinct cuts is
minus half the diagonal sum. Restoring it uses
\[
 \frac{3\alpha}{2}\E_3 s(a)^2 A_{Y(D)}[I(a),I(a)]
\]
on gaps \(a,b,D\). The extra case \(D=n-2\) in this
three-gap average contributes zero since \(u=2\), \(a=b=1\)
and \(s(1)=0\).
\item \emph{Circle.} Fix a proper root \(x\) in \(\mathbb Z/n\)
and set \(H_x(y)=(\ind{y>x},\{Y(y),Y(x-y)\})\), using residues for
subtraction. Take \(y,z\) independently from the proper sites
other than \(x\). The conditional mean of
\(P_{Y(x)}[H_x(y),H_x(z)]\), for a positive semidefinite \(P_{Y(x)}\),
is nonnegative. Removing the diagonal costs
\(\alpha\E_{x\ne y}P_{Y(x)}[H_x(y),H_x(y)]\).
The three distinct sites are the cuts of a four-gap composition;
choose the root rank uniformly. For order \(a,b,c,d\), the root of
rank two is \(a+b\), with mark pairs \(\{Y(a),Y(b)\}\) and
\(\{Y(n-d),Y(n-c)\}\). For rank three choose \(x=n-d\) and cuts
\(a,x-c\); reflection gives the rank-one version. All have subset
mask expressions.
\end{enumerate}

\subsection*{Marginal and repeat tests}
For a directed mark \(i\), let \(p_r(i)\) be the fraction of its
two entries equal to \(r\), and let \(X_i,Y'_i,Z_i\) indicate
the unordered types \(01,02,12\), respectively. Put
\(B_i=X_i+Y'_i\). Take \((E_i,E'_i,E''_i)\) to be
\((Z_i,X_i,Y'_i)\) in form 1 and \((X_i,Y'_i,Z_i)\) in form 2.
Thus \(p_0(i),B_i,E_i\) have means \(p,B,E\) on a uniform cut.
In a closed box \([l,u]\times[b,v]\times[L,U]\) use the vector
\[
\begin{aligned}
 S(i)=\big(&p_0(i)-p_1(i),\,p_0(i)-p_2(i),\,B_i-b,\,v-B_i,\\
          &p_0(i)-l,\,u-p_0(i),\,E_i-L,\,U-E_i,\,E_i-E'_i,\,E_i-E''_i\big).
\end{aligned}
\]
All ten means are nonnegative. On two distinct cuts \(x,y\)
multiply the mean on an independent third cut by a nonnegative
vector \(g(x,y)\). The correction for sampling that third cut
distinct is
\(\alpha\,g(x,y)\cdot(S(Y(x))+S(Y(y)))\).
Here \(g\) is chosen by the sorted triple of marks of the
three gaps determined by \(x,y\); consequently the correction
averages to \(2\alpha\E_3 g\cdot S(Y(a))\), with \(a\) an end gap.
This does not require the marginal constraints to hold after
conditioning on the first two marks.

For gaps \(a,b,c,d\), let \(\mathcal L\) say the coloring of the
fifteen sites is unchanged by exchanging \(a,c\). This is forced
by \(a=c\). If \(g_0\ge0\) is symmetric in its first two marks
and zero when they coincide, then
\[
 \E_4\ind{\mathcal L}\,g_0(Y(a),Y(a+b),Y(d))
 \ \ge\ \frac{3\alpha}{2}\E_3 g_0(Y(x),Y(y),Y(d)).
\]
Indeed, compositions with \(a=c\) correspond to triples
\(x=a<y=a+b,d\) on the right. They contribute half the raw
sum, since the omitted ties contribute zero. Average over the
exchanged pair and the other gap order. Finally add the actual
endpoint's reflection-invariant local term \(2E/(j+1)\);
its three-gap version uses \(E_{Y(a)}\) on the first gap.
Indeed, that gap has probability \((n-a-1)/\binom{n-1}2\) at
\(a\). Averaging this weight with the weight at \(n-a\) gives
\(1/N\), and reflection preserves the indicator.

\subsection*{Spectral terms}
Set \(f(0)=0\) and \(f(x)=2\ind{\kappa(x)=0}-1\) otherwise.
For \(\sigma=+1,-1\) take \(\theta=0,1/2\), respectively.
For \(0\le m<n\) put
\[
 \chi_m(x)=e^{2\pi i(m+\theta)x/n},\qquad
 \widehat f_m=\frac1n\sum_{x=0}^{n-1} f(x)\overline{\chi_m(x)},
 \qquad Z_\sigma=\sum_{m=0}^{n-1}|\widehat f_m|^4 .
\]
The convolution \(\sum_y\sigma^{[y>x]}f(y)f((x-y)\bmod n)\)
has Fourier coefficients \(n\widehat f_m^2\), since
\(\chi_m(x+n)=\sigma\chi_m(x)\). Parseval and expansion of
the square at each root give
\[
 n^3 Z_\sigma =
 N(N-1)(N-2)\E_4 Z_\sigma^{\rm loc}
       +N(N-1)+N^2(1-2B)^2 .
\]
Here \(Z_\sigma^{\rm loc}\) is the circle cut average of
\(\sigma^{[y>x]+[z>x]} f(y)f(x-y)f(z)f(x-z)\), with all three
cuts distinct and nonzero. For nonzero root the collision
\(y=z\) contributes one except at zero and the root. At the
zero root the squared sum is \(N^2(1-2B)^2\).
If \(Z_\sigma\le\zeta(N/n)^2\) and
\(b_0=\max(0,1-2v,2b-1)\), the exact spectral addition with
multiplier \(w\ge0\) is
\[
 w\left(\zeta-Z_\sigma^{\rm loc}
       +\frac{4\zeta-1-b_0^2}{j}
       +\frac{2\zeta-b_0^2}{j(j+1)}\right).
\]
Its mean is nonnegative. Here are the caps, needed only for
nonzero multipliers:
\[
\begin{array}{cclc}
 \toprule
 n&\sigma&\text{condition}&\zeta\\ \midrule
 \text{odd}&-&\text{either form}&.54\\
 \text{even}&+&\text{form 1}&.54\\
 \text{even}&-&\text{either form}&.50\\
 \text{even}&-&B\ge.60&.38\\ \bottomrule
\end{array}
\]

For the first two caps there is a real parity character.
Write \(a,b_*\) for the proper even and odd counts of color \(0\),
put \(\rho=47/55\), \(d=1/N\), and divide all coefficients by
\(\sqrt{N/n}\) so the sum of squared moduli is one. The parity
coefficient has modulus \(r=s/\sqrt{1+d}\), where \(s=2|a-b_*|/N\)
for odd \(n\), and \(s=|2(a-b_*)+1|/N\) for even \(n\).
To see that \(s\le\rho\), first suppose \(a\ge b_*\).
By Proposition~\ref{prop:dense} more than \(8k/55\) evens
miss color \(0\). For odd \(n\) this gives
\(a<k-1-8k/55<\rho(k-1)\). For even \(n\) we are in form 1,
so the endpoint has color \(0\) and \(a+1<\rho k\).
Thus \(2a+1<\rho(2k-1)\) in this case. If \(b_*>a\),
the odd-site bound instead gives
\(s\le 2b_*/N<.81k/(k-1)\le .81\cdot22/21<\rho\).
The constant coefficient, where present, has modulus at most
\(.34\); other coefficients are conjugate-paired. If \(r^2\le1/2\)
no squared modulus exceeds \(1/2\), which already gives the cap.
Otherwise subtract the signed parity character agreeing most
often with \(f\). Its mean absolute difference, in the new
normalization, is \(\sqrt{1+d}-r\); each other modulus is at most
this value. Thus the normalized fourth moment is at most
\[
 r^4+(\sqrt{1+d}-r)^2(1-r^2)
    =1+d-2s+\frac{2s^3-ds^2}{1+d}
    \le 1-2\rho+2\rho^3 < .54 .
\]
The last expression before the inequality increases with \(s\)
on \(s\ge1/\sqrt2\) for \(0\le d\le1/42\), and at \(s=\rho\) decreases
with \(d\) there.

For even \(n\) with \(\sigma=-1\), every coefficient is conjugate-paired.
Every squared modulus is at most \(1/2\). For \(B\ge.60\) sharpen
this to \(.427\). The order \(q=2n/\gcd(2\nu+1,2n)\) of
\(\chi_\nu\) satisfies \(v_2(q)=v_2(2n)\), since the divisor is odd.
Thus \(4\mid q\), and \(q=4\) forces \(n\equiv2\pmod4\).
In this case only even sites contribute to the real part, whose
normalized modulus is at most \(\sqrt{n/N}/2\).
Since \(\chi_\nu(n-x)=-\overline{\chi_\nu(x)}\), the sine weights
agree at reflected sites. The signs of \(f\) cancel on crossing
pairs, leaving an imaginary part of modulus at most \(1-B\).
Hence the squared modulus is at most \(n/(4N)+.40^2<.427\).
For \(q\ge12\), maximizing the projection onto a fixed direction
orients the equally spaced unit representatives to lie in a
half-circle. Summing the consecutive roots gives the modulus bound
\(\sqrt{n/N}\,2/(q\sin(\pi/q))\). Its square is less than \(.427\).
For \(q=8\) the order formula forces \(n=4m\), where \(m\ge11\) is odd. Before deleting the site zero
there are \(m\) visits to each of four directions modulo sign.
Four oriented consecutive eighth roots have sum \(T\) with
\(|T|^2=4+2\sqrt2\). For the real representative \(e_0\) among
those roots, \(\langle T,e_0\rangle\ge1\). Deleting its visit at
zero bounds the squared modulus by
\[
 \frac{(4+2\sqrt2)m^2-2m+1}{4m(4m-1)}
 <\frac{2+\sqrt2}{8}<.427 .
\]
The first inequality is equivalent to \((2-\sqrt2)m>2\).
With sum \(1/2\) over one squared modulus from each conjugate
pair, the fourth moment is at most
\(2(.427^2+.073^2)<.38\).

\subsection*{The finite comparisons}
One certificate row supplies rational coefficients for the neutral
identities and cut terms, nonnegative gate, spectral and repeated-gap
coefficients, and a closed box for the three marginals. Positive
semidefiniteness of the required matrices is tested by exact
symmetric elimination.

Here is a key to the JSON rows in \texttt{finite-maximum/endpoint}.
Indices start at zero. The first entry is a scale \(M_0>0\). The
second is \((l,u,b,v,\zeta_+,\zeta_-,L,U,o,\mathrm{form},-1,j_0)\),
with the first eight values in hundredths. The last two entries
specify no upper limit and a lower limit \(j_0\le41-o\) on \(j\).
A cap with zero weight is unused. Divide all remaining arrays by
\(M_0\). In file order they are as follows.
\begin{itemize}
\item The 16 projection weights omit index 6 by setting it to zero.
In \texttt{check\_projection.py}, row \(r\) uses one half of each entry of
\texttt{NEUTRAL[r]} as coefficients on \texttt{FLAGS}, and the masks
in \texttt{THREE[r]} with signs \(+,-,+,-,\ldots\) for \(B_3\).
The 54 signed weights use index \(18a+6b+c\) for \(W_{abc}\)
when \(rs\ne0\). Otherwise the signed term vanishes.
\item The six full, nine nested and six circle matrices store upper
triangles row by row, of orders \(6,36,90\), respectively.
Use unsigned index order for the full matrices and directed mark
order for the nested ones. Number strict pairs of marks
lexicographically, then append the nine ties for circle terms.
Add 45 for \(y>x\). The six stored circle matrices belong
to roots \(0,1,2,4,5,8\), respectively. Double the matrices
at \(1,2,5\) and set \(P_3=P_6=P_7=0\).
\item The 165 ten-vectors use lexicographic order on nondecreasing
triples of marks. The two spectral weights are in order \(+,-\).
The 324 repeated-gap weights use 36 times the last mark plus the
strict pair index of the first two, with value zero for ties.
\end{itemize}

There are \(107{,}634\) orbits of colorings of the fourteen proper masks
under \(S_4\times S_2\), permuting gaps and exchanging
the two nonreference colors. To enumerate them, the checker first
takes \(S_4\times S_3\)-orbits on all fifteen masks. Every gap
permutation fixes the total mask. Sending its color to \(0\)
therefore gives the desired bijection of orbits, since any two
such relabelings differ only by a permutation fixing \(0\).
This keeps the reference color of Section~\ref{sec:first} fixed
when testing the inequalities.

One can enumerate the fifteen-mask orbits by first fixing
the multiplicities \(4,\,3+1,\,2+2,\,2+1+1\) on the singleton
sites and then exhausting the remaining eleven sites, keeping one
representative under the stabilizer. These abstract patterns include all realized patterns, but need not
assign the same color to coincident subset sums.
After normalizing the total, test the average of the two
nonreference labelings in form 1 and each separately in form 2.

After multiplication by \(1{,}080{,}000M_0\) and summing the two
labelings in form 1, the difference in
\eqref{eq:target} is \(X+A/j+B'/(j(j+1))\) with integer
coefficients. A row starting at \(j_0\) checks three strict signs:
\[
 (Xj_0+A)(j_0+1)+B'<0,\qquad X(2j_0+1)+A<0,\qquad X<0.
\]
These are the constant, linear and quadratic coefficients after
clearing \(j(j+1)\) and writing \(j=j_0+t\) with \(t\ge0\).
They certify the entire infinite range.

For completeness of the cover, subdivide the necessary region
of Section~\ref{sec:first} at all box endpoints and check inclusion
of every feasible open cell in some closed box. For a cell
\((l,u)\times(b,v)\times(L,U)\), put
\(p_*=\max(l,b/2)\) and \(E_*=\max(L,b/2)\).
In form 1 the exact feasibility conditions are
\[
 p_*<u,\qquad E_*<U,\qquad 2p_*+b+2E_*<2 .
\]
Indeed \(B>b\) and \(p,E\ge B/2\) force the three strict
inequalities. Conversely take \(p=p_*+\epsilon\),
\(E=E_*+\epsilon\) and \(B=b+\epsilon\) for sufficiently small
\(\epsilon>0\). In form 2 feasibility is equivalent to
\(\max(b,L)<\min(v,2U,2u)\). The feasible regions have interior
for either parity, so continuity and the closed boxes also cover
the boundaries. The checks are:
\[
\begin{array}{ccrr}
 \toprule
 \text{Parity of }n&\text{Form}&\text{Certificate rows}&
               \text{Feasible open cells}\\ \midrule
 \text{even}&1&10&33\\
 \text{even}&2&13&56\\
 \text{odd}&1&1&1\\
 \text{odd}&2&5&14\\ \bottomrule
\end{array}
\]
All three sign comparisons are strict in every row,
and every feasible cell is covered.

\section*{Acknowledgments}
Mira posed the exact finite optimization question and directed
the investigation. OpenAI's GPT-6.3 Astra developed the
mathematical proof and the exact certificate routines. OpenAI
assistants prepared and revised the manuscript, independently
checked the arguments and replayed the certificates.

\end{document}